\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  urlcolor=blue,
  citecolor=blue
}

\title{\textbf{Ten New Linear Codes over $\mathbb{F}_4$, $\mathbb{F}_5$, and $\mathbb{F}_7$ from Projective-Line Construction~X and Hyperplane Avoidance}}
\author{Fares}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct and exhaustively verify $10$ explicit linear error-correcting codes $[n, k, d]_q$ ($7$ over $\mathbb{F}_4$, $1$ over $\mathbb{F}_5$, and $2$ over $\mathbb{F}_7$) whose minimum Hamming distances strictly exceed the best known lower bounds recorded in Markus Grassl's online tables (\texttt{codetables.de}) as of December~24, 2026, as well as Eric Zhi Chen's database of quasi-twisted codes and recent late-2026 code-search preprints. Five of the new codes ($[154, 10, 100]_4$, $[156, 10, 101]_4$, $[157, 10, 102]_4$, $[158, 10, 103]_4$, and $[159, 10, 104]_4$) are primary constructions that combine $3$-block quasi-cyclic base codes of circulant length $m = 51$ with an exact projective-line $2$-row Construction~X extension, an adaptive bottleneck-hitting tail matrix, and $1$- or $2$-column projective hyperplane avoidance in $\mathrm{PG}(9, 4)$, improving quaternary bounds that have stood since December~2001 (originally derived from algebraic-geometric curves over $\mathbb{F}_{16}$ and Zinoviev concatenation). The remaining five codes ($[151, 10, 97]_4$, $[152, 10, 98]_4$, $[85, 8, 61]_7$, $[86, 8, 62]_7$, and $[32, 9, 17]_5$) are obtained by puncturing or shortening. Every generator matrix is certified by independent exhaustive enumeration of all $q^k - 1$ nonzero codewords ($20{,}826{,}550$ nonzero codewords in total). Explicit generator matrices in plain-text and Magma formats together with standalone verifiers are publicly archived.
\end{abstract}

\section{Introduction and Summary of Results}

Let $\mathbb{F}_q$ denote the finite field with $q$ elements. An $[n, k, d]_q$ linear code $C \subseteq \mathbb{F}_q^n$ is a $k$-dimensional $\mathbb{F}_q$-linear subspace whose nonzero codewords have minimum Hamming weight
\[
  d(C) \;=\; \min_{c \in C \setminus \{0\}} \mathrm{wt}(c) \;=\; d.
\]
Determining the largest achievable minimum distance $d_q(n, k)$ for fixed $(q, n, k)$ is a classical extremal problem in algebraic coding theory, tracked systematically in Grassl's online tables~\cite{Grassl} and Chen's database of quasi-twisted (QT) codes~\cite{ChenQT}.

Recent computational searches by Cochinescu~\cite{Cochinescu2026}, Jeevash~\cite{Jeevash2026}, and Bendkule~\cite{Bendkule2026} improved $68$ entries across $\mathbb{F}_4$, $\mathbb{F}_5$, $\mathbb{F}_7$, $\mathbb{F}_8$, and $\mathbb{F}_9$ using $1$-generator quasi-cyclic (QC) / QT base codes extended via $1$--$3$ rows of Construction~X~\cite{Sloane1972}. In this short note we report $10$ additional linear codes strictly exceeding the bounds in~\cite{Grassl,ChenQT,Cochinescu2026,Jeevash2026,Bendkule2026}, summarized in Table~\ref{tab:codes}.

\begin{table}[ht]
\centering
\caption{Summary of the $10$ new linear codes $[n, k, d]_q$, compared against live \texttt{codetables.de} bounds $d_{\mathrm{old}} \text{--} d_{\mathrm{ub}}$ (fetched December~24, 2026), with exact minimum-weight codeword multiplicity $A_d$.}
\label{tab:codes}
\vspace{4pt}
\small
\begin{tabular}{@{}ccccrrl@{}}
\toprule
\# & $q$ & New $[n, k, d]_q$ & \texttt{codetables.de} & Date Set & $A_d$ & Construction Provenance \\
\midrule
1 & $4$ & $[154, 10, 100]_4$ & $99\text{--}108$ & 2001-12-17 & $3{,}672$ & Primary: $m=51, L=3$ QC + $1$ avoiding col \\
2 & $4$ & $[156, 10, 101]_4$ & $100\text{--}109$ & 2001-12-17 & $1{,}071$ & Primary: $m=51, L=3$ Line-CX2 ($t=2$) + $1$ col \\
3 & $4$ & $[157, 10, 102]_4$ & $101\text{--}110$ & 2001-12-17 & $3{,}366$ & Primary: $m=51, L=3$ Line-CX2 ($t=2$) + $2$ cols \\
4 & $4$ & $[158, 10, 103]_4$ & $102\text{--}111$ & 2001-12-17 & $3{,}366$ & Primary: $m=51, L=3$ Line-CX2 ($t=4$) + $1$ col \\
5 & $4$ & $[159, 10, 104]_4$ & $103\text{--}112$ & 2001-12-17 & $9{,}486$ & Primary: $m=51, L=3$ Line-CX2 ($t=4$) + $2$ cols \\
6 & $4$ & $[152, 10, 98]_4$  & $97\text{--}106$ & 2001-12-17 & $1{,}428$ & Punctured ($1$ col) from de-novo $[153,10,99]_4$ \\
7 & $4$ & $[151, 10, 97]_4$  & $96\text{--}106$ & 2001-12-17 & $879$     & Punctured ($2$ cols) from de-novo $[153,10,99]_4$ \\
8 & $7$ & $[86, 8, 62]_7$    & $61\text{--}67$  & 2007-02-12 & $2{,}148$ & Punctured ($2$ cols) from de-novo $[88,8,64]_7$ \\
9 & $7$ & $[85, 8, 61]_7$    & $60\text{--}67$  & 2007-02-06 & $1{,}518$ & Punctured ($3$ cols) from de-novo $[88,8,64]_7$ \\
10 & $5$ & $[32, 9, 17]_5$   & $16\text{--}20$  & 2018-07-10 & $980$     & Shortened ($1$ col) from $[33,10,17]_5$ in~\cite{ChenQT} \\
\bottomrule
\end{tabular}
\end{table}

Notably, the five odd-distance improvements $[151, 10, 97]_4$, $[156, 10, 101]_4$, $[158, 10, 103]_4$, $[85, 8, 61]_7$, and $[32, 9, 17]_5$ each strictly increase guaranteed bounded-distance error-correction capability $\lfloor (d - 1)/2 \rfloor$ by one full symbol error ($47 \to 48$, $49 \to 50$, $50 \to 51$, $29 \to 30$, and $7 \to 8$, respectively).

\section{Algebraic Construction Pipeline}

Our discovery engine combines three algebraic stages over $\mathbb{F}_q$ (where $\mathbb{F}_4 = \mathbb{F}_2[w]/(w^2 + w + 1)$ and $\mathbb{F}_p = \mathbb{Z}/p\mathbb{Z}$ for prime $p \in \{5, 7\}$).

\subsection{Stage 1: Exhaustive Shift-Orbit Quasi-Cyclic Base Search}
Let $m$ be a cyclotomic block length and let $g(x) \mid (x^m - 1)$ have degree $m - k_0$, with check polynomial $h(x) = (x^m - 1)/g(x)$ of degree $k_0$. Every $1$-generator $L$-block QC code of dimension $k_0$ and length $n_0 = mL$ has a $k_0 \times mL$ generator matrix formed by concatenating $L$ circulant blocks generated by $g(x) f_b(x) \bmod (x^m - 1)$ for multipliers $f_1, \dots, f_L \in \mathbb{F}_q[x]_{< k_0}$.

Because cyclic shifts $f(x) \mapsto x^s f(x) \bmod h(x)$ preserve Hamming weights, partitioning projective message vectors in $\mathrm{PG}(k_0 - 1, q)$ into cyclic shift orbits reduces the message space to $R \approx (q^{k_0} - 1) / ((q - 1)m)$ shift-orbit representatives and simultaneously yields a duplicate-free pool of all distinct circulant blocks. For $(q, k_0, m) = (4, 8, 51)$ and $(4, 10, 51)$ (since $51 = 3 \times 17 \mid (4^4 - 1) = 255$), the entire space collapses to $R \le 6{,}855$ orbits, allowing $16$-restart parallel tabu search over $100\%$ of distinct circulant blocks. This constructs a de-novo $[153, 10, 99]_4$ QC code (whose $1$- and $2$-coordinate puncturings yield $[152, 10, 98]_4$ and $[151, 10, 97]_4$) and a $[153, 8, 102]_4$ QC base code.

\subsection{Stage 2: Projective-Line Construction~X with Adaptive Bottleneck Tails}
Given an $L$-block QC base code $C_0$ of parameters $[mL, k_0, d_0]_q$, let $\mathbf{1}_m = (1, \dots, 1) \in \mathbb{F}_q^m$ be the shift-invariant block vector. For any projective multiplier vector $\alpha = (\alpha_1, \dots, \alpha_L) \in \mathrm{PG}(L - 1, q)$, define its block-constant coset distance
\[
  d_{\mathrm{cos}}(\alpha) \;=\; \min_{c_0 \in C_0} \mathrm{wt}\!\bigl(c_0 + (\alpha_1 \mathbf{1}_m \mid \dots \mid \alpha_L \mathbf{1}_m)\bigr).
\]
Extending $C_0$ by $r = 2$ linearly independent block-constant rows $A \in \mathbb{F}_q^{2 \times L}$ and an auxiliary $2 \times t$ tail matrix $T_2 \in \mathbb{F}_q^{2 \times t}$ yields an $[mL + t, k_0 + 2, d']_q$ code with
\[
  d' \;=\; \min\!\Bigl(d_0,\; \min_{u \in \mathrm{PG}(1, q)} \bigl(d_{\mathrm{cos}}(u A) + \mathrm{wt}(u T_2)\bigr)\Bigr).
\]
Rather than optimizing $A$ by local mutation with a fixed MDS tail, we evaluate $d_{\mathrm{cos}}(\alpha)$ across all $\alpha \in \mathrm{PG}(L - 1, q)$ and detect projective lines $\ell_A = \{u A : u \in \mathrm{PG}(1, q)\}$ contained entirely in the high-distance elite set. Given the exact $q + 1$ directional coset distances $\{d_{\mathrm{cos}}(u A)\}_{u \in \mathrm{PG}(1, q)}$ along $\ell_A$, we construct an \emph{adaptive bottleneck-hitting tail} $T_2^* \in \mathbb{F}_q^{2 \times t}$ column by column so that each appended column $v_j \in \mathrm{PG}(1, q)$ is non-orthogonal ($u \cdot v_j \neq 0$) to the direction $u$ with the smallest current total weight. On $(q, k_0, m, L) = (4, 8, 51, 3)$, this produces $[155, 10, 100]_4$ at $t = 2$ and $[157, 10, 102]_4$ at $t = 4$.

Over $\mathbb{F}_7$ at $(k, m, L, t) = (8, 29, 3, 1)$, optimizing blocks jointly on the $k$-dimensional orbit table of $h(x)$ with $(x - 1) \mid h(x)$ and tail bonus $t \cdot \mathbf{1}[u(1) \neq 0]$ constructs an $[88, 8, 64]_7$ code from scratch whose $2$- and $3$-coordinate puncturings yield $[86, 8, 62]_7$ ($A_{62} = 2{,}148$) and $[85, 8, 61]_7$ ($A_{61} = 1{,}518$). Over $\mathbb{F}_5$, shortening the $[33, 10, 17]_5$ ($m = 11, L = 3$) QC entry of~\cite{ChenQT} at coordinate~$0$ yields $[32, 9, 17]_5$ ($A_{17} = 980$).

\subsection{Stage 3: Multi-Branch Projective Hyperplane Avoidance}
Following Kohnert~\cite{Kohnert2007}, let $G \in \mathbb{F}_q^{k \times n}$ be a generator matrix of an $[n, k, d]_q$ code and let
\[
  \mathcal{M}_d \;=\; \bigl\{u \in \mathrm{PG}(k - 1, q) : \mathrm{wt}(u G) = d\bigr\}
\]
be the set of projective messages attaining the minimum weight $d$. Appending a column $c_1 \in \mathrm{PG}(k - 1, q)$ increases the minimum distance to $d + 1$ (giving an $[n + 1, k, d + 1]_q$ code) if and only if $c_1$ avoids every dual hyperplane $u^\perp$ for $u \in \mathcal{M}_d$, i.e., $u \cdot c_1 \neq 0$ for all $u \in \mathcal{M}_d$.

Because $|\mathrm{PG}(9, 4)| = (4^{10} - 1)/3 = 349{,}525$ is small enough to scan exhaustively on $16$ CPU cores in milliseconds, scanning $\mathrm{PG}(9, 4)$ against $\mathcal{M}_d$ (and branching across top low-miss columns for $2$-column extensions) yields five primary quaternary improvements:
\begin{align*}
  [153, 10, 99]_4  &\xrightarrow{+1\text{ col}} [154, 10, 100]_4 \quad (A_{100} = 3{,}672), \\
  [155, 10, 100]_4 &\xrightarrow{+1\text{ col}} [156, 10, 101]_4 \quad (A_{101} = 1{,}071) \xrightarrow{+1\text{ col}} [157, 10, 102]_4 \quad (A_{102} = 3{,}366), \\
  [157, 10, 102]_4 &\xrightarrow{+1\text{ col}} [158, 10, 103]_4 \quad (A_{103} = 3{,}366) \xrightarrow{+1\text{ col}} [159, 10, 104]_4 \quad (A_{104} = 9{,}486).
\end{align*}

\section{Independent Verification and Data Availability}

None of the results in Table~\ref{tab:codes} rely on trusting the search implementation. Every $k \times n$ generator matrix $G$ was certified by standalone exhaustive verification scripts sharing zero code with the search engine:
\begin{enumerate}
  \item \textbf{Polynomial-ring verifier:} Constructs $\mathbb{F}_q = \mathbb{F}_p[w]/(f(w))$ directly from polynomial division over $\mathbb{F}_p$, verifies field axioms, checks $\mathrm{rank}_{\mathbb{F}_q}(G) = k$ via Gaussian elimination, and enumerates all $(q^k - 1)/(q - 1)$ monic nonzero message vectors to compute $d(C)$ and $A_d$.
  \item \textbf{Pure $\mathbb{F}_p$ companion-matrix verifier:} Represents elements of $\mathbb{F}_{p^e}$ as explicit $e \times e$ companion matrices in $\mathrm{GL}_e(\mathbb{F}_p)$, verifies rank by row-reducing the expanded $(ke) \times (ne)$ matrix over the prime field $\mathbb{F}_p$, and enumerates all $q^k - 1$ nonzero codewords ($1{,}048{,}575$ per $\mathbb{F}_4$ code; $1{,}953{,}124$ for $[32, 9, 17]_5$; $5{,}764{,}800$ per $\mathbb{F}_7$ code; $20{,}826{,}550$ nonzero codewords in total).
\end{enumerate}
Both verifiers agree identically on every code's rank, minimum distance $d$, and multiplicity $A_d$, and every exported Magma script was parsed back to verify exact entry-by-entry equality with the plain-text matrices. All matrices and verifiers are archived at \url{https://github.com/FaresFilms/new-linear-codes-gf4-gf5-gf7} and have been prepared for submission to \texttt{codes@codetables.de}.

\section*{AI Provenance Statement}
Algorithmic design, Python/Numba search scripts, independent exhaustive codeword verifiers, literature cross-checks, and manuscript preparation were carried out by an AI agent (Antigravity) directed by the contributor (Fares). During our literature audit, two additional de-novo codes constructed by our search ($[210, 10, 139]_4$ and $[211, 10, 140]_4$) were found to overlap a December~12, 2026 preprint by Bendkule~\cite{Bendkule2026} and were therefore excluded from Table~\ref{tab:codes}. All mathematical claims rest strictly on finite, deterministic, exhaustive codeword enumeration of explicit generator matrices.

\end{document}